\documentclass[12pt]{article}
\usepackage[letterpaper,textwidth=5.84in,textheight=8.12in,top=1.38in,headheight=16pt,headsep=22pt,footskip=32pt]{geometry}
\usepackage{graphicx}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\definecolor{ink}{HTML}{18314B}
\definecolor{accent}{HTML}{564387}
\usepackage[linkcolor=accent,citecolor=accent,urlcolor=accent,colorlinks=true]{hyperref}
\hypersetup{pdftitle={The final gap between partition sizes},pdfauthor={Jaden Wong},pdfsubject={Selecting a missing-size interval as parts arrive}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\theoremstyle{definition}

\newcommand{\lead}[1]{\par\medskip\noindent\textcolor{accent}{\textbf{#1}}\enspace}

\selectfont
\begin{document}
\thispagestyle{plain}
\noindent{\color{accent}\small\scshape Combinatorial probability}\par
\vspace{.8em}
\noindent{\color{ink}\LARGE\bfseries The final gap between partition sizes\par}
\vspace{.55em}
\noindent{\Large Selecting a missing-size interval as parts arrive\par}
\vspace{.9em}
\noindent Contributed by Jaden Wong \hfill {\small MSC 2020 \enspace 60G40}\par
\vspace{.6em}
{\color{accent}\hrule height 1pt}

\begin{abstract}
In a uniform integer partition read from small to large we mark a jump that skips at least one size. We determine the decision exactly when at most two further parts can fit, including a change of action between adjacent residual sums. At size ten, the best fixed cutoff wins on 27 of 42 outcomes. Allowing an arbitrary predetermined set of eligible times gives 27 wins, and allowing the decision to depend on the observed history gives 28. We exhibit two histories at the same time requiring strictly different actions. We also evaluate the marginal gains of up to five selections.
\end{abstract}

\section{An observation problem}

Choose a uniform integer partition of $n$ and reveal its parts in nondecreasing order with repetitions. Treat zero as a fictitious predecessor. A candidate is a jump of at least two, so the part just announced exposes a nonempty interval of missing sizes. We ignore sizes above the largest part. The objective is to select the final such jump. The clock is the cumulative sum, with no decisions between part announcements.

Static statistics of missing parts are studied in \cite{specific}. Here a jump can reveal several absent sizes at once, yet it creates only one opportunity. The total number of future parts is hidden. Seeing a repeated size uses some remaining sum without advancing the lower bound on future parts.

\lead{Rules of play.}
Only a candidate can be marked. The decision must precede the next observation. A mark cannot be moved or recalled. With a budget of $b$ marks, the payoff is one exactly when the last candidate is among the marked occurrences. If there are no candidates the payoff is zero. Our default budget is one. An observer may leave marks unused and knows the size parameter before play begins. The probability model is uniform on the underlying objects, so the scores reported below are counts unless explicitly normalized.

\lead{Relation to last-success problems.}
Bruss \cite{bruss} discusses the odds theorem in the independent setting. Ano \cite{ano} distinguishes recursive multiple stopping from the stronger monotonicity needed for one-step look-ahead rules. We use backward induction on revealed information. We do not assume that successive candidate indicators are independent, or that a one-mark stopping region automatically works with several marks. The first result below uses the special structure of this experiment.

\section{Counting the possible continuations}

Let $a$ be the most recent part and $r$ the remaining sum. Start at $(n,0)$. A new part $j$ is at least $\max(1,a)$ and at most $r$. If $j<r$, require $2j\le r$ so that at least one further part fits. Each eligible branch has weight one. Its new state is $(r-j,j)$ and it is a candidate just when $j\ge a+2$. For positive $a$,
\[
 W(r,a)=[x^r]\prod_{j=a}^\infty(1-x^j)^{-1}.
\]
The product chooses each multiplicity independently before extracting a coefficient. Only terms through degree $r$ matter.

A suffix free of further jumps either stays at $a$ or uses every size from $a+1$ up to some largest value $a+d$. Repetitions of $a$ are optional. Hence the success count upon accepting a current candidate is
\[
 Z(r,a)=[x^r]\frac{1}{1-x^a}
 \sum_{d\ge0}\prod_{i=1}^{d}\frac{x^{a+i}}{1-x^{a+i}} .
\]
This decomposition uses the maximum, so a suffix with several copies of its largest part is counted only once.

\section{When at most two parts fit}

\begin{thm}
At a candidate of size $a\ge2$, if $a\le r<2a$ the single forced part makes acceptance optimal precisely for $r=a,a+1$. For $r=2a+s$ with $0\le s<a$ the following rule is optimal. Accept at $s=0,1$ and decline at $s\ge2$.
\end{thm}
\begin{proof}
In the first range the only suffix is $(r)$ and its jump can be read directly. In the second range the possible suffixes are the singleton $(r)$ and the pairs
\[
 (a+j,a+s-j),\qquad 0\le j\le\lfloor s/2\rfloor.
\]
The singleton always jumps. A pair has no jump precisely when $j\le1$ and $s-2j\le1$. For $s=0,1$ the unique pair has no jump, giving a tie between accepting and waiting. For $s=2,3$ exactly one of the two pairs has no jump. For larger $s$ every pair has a jump.

A continuation can win whenever the suffix has a jump. Upon seeing its first part the observer knows whether there is a second part and, if so, its exact size. Thus the last jump can be located in time to act, even when both transitions jump. Comparing the counts proves the rule.
\end{proof}
For $a\ge3$ the transition from $s=1$ to $s=2$ takes the rule from indifference to strict waiting. The lower range has a second change, since a forced final jump eliminates the value of the current candidate. With $r=0$ the candidate must be taken. These observations describe separated portions of the decision set without any large-sample approximation.

\section{The cost of spending one mark}

Fix an observation prefix. A completion means a full underlying object consistent with that prefix. Hidden choices already made by nature must still be counted if the observer has not seen them. Two prefixes can share a state when their future weighted decision problems agree. If several distinct observed moves have identical successor problems, their number appears as a multiplicity. For clarity all masses below refer to one copy before multiplying by this incoming multiplicity.

Write $W$ for the mass of completions and $Z$ for the mass with no future candidate, both measured just after the current observation. Let $V_b$ count the maximum wins obtained by using up to $b$ marks on strictly later candidates. It gives no credit for the current or any earlier choice. In particular $V_0=0$ and all $V_b$ vanish at leaves. At a leaf $Z=W$. The fact that $V_b$ ignores a previous mark is harmless when a new candidate occurs, because that event makes all older marks incapable of being last.

\begin{lem}
At a candidate with $b\ge1$ remaining marks the optimal score including the current opportunity is
\[
 A_b=\max\{V_b,Z+V_{b-1}\}.
\]
At a noncandidate, use $A_b=V_b$. Before the next observation the future value is the sum of the child values $A_b$ with their multiplicities.
\end{lem}
\begin{proof}
Declining retains the entire budget. Marking wins on all $Z$ completions with no later event. On the disjoint set with at least one future event it leaves exactly the problem with $b-1$ marks. The definition of $V_{b-1}$ already assigns zero to completions with no later event. Thus addition is exact. Different observed child branches can use different policies, so the optimum of the continuation is obtained by adding their optimized scores. A randomized choice at a given history produces a convex combination and cannot exceed the larger score.
\end{proof}

\begin{thm}\label{insert}
Let $g_b=V_b-V_{b-1}$. These gains are nonnegative and nonincreasing in $b$. At a candidate the list of gains including the current opportunity is the descending list obtained by inserting the number $Z$ among the $g_b$. Marking now is optimal if and only if $Z\ge g_b$.
\end{thm}
\begin{proof}
At a leaf all future gains are zero. Suppose the future gains are ordered at a child. The sum of the largest $b$ entries after inserting $Z$ either omits it, giving $V_b$, or includes it, giving $Z+V_{b-1}$. The lemma takes the larger. Differencing these partial sums recovers the ordered list. A noncandidate changes nothing. Moving one step backwards adds the gain lists coordinate by coordinate with nonnegative integer weights, preserving their order. Induction proves the claim at all nodes. Subtracting $V_{b-1}$ from the comparison gives the last assertion.
\end{proof}

This proof also justifies keeping only five gains when that is the largest budget requested. An entry discarded below fifth place can never enter the first five by inserting a new value. The child lists must be added by position. Pooling them into one long sorted list would let a policy transfer unused capacity between mutually exclusive observations.

\section{A decision that depends on the history}

At size ten the complete population has 42 outcomes. Of these 10 have no candidate. The following two feasible observation sequences reach candidates at clock reading 5. The displayed entries are parts, including repetitions, in weakly increasing order. Zero is implicit before the first part.
\begin{center}\footnotesize\begin{tabular}{lrrrl}\toprule Prefix & $W$ & $Z$ & $g_1$ & Action\\\midrule
\texttt{1 1 3} & 1 & 0 & 1 & Wait\\
\texttt{5} & 1 & 1 & 0 & Mark\\
\bottomrule\end{tabular}\end{center}

Here $W$ counts consistent outcomes, $Z$ counts wins on marking now, and $g_1$ is the optimum on declining with one mark. At the first state waiting earns 1 more wins than immediate selection. At the second, immediate selection earns 1 more. This is a conditional comparison. It does not by itself prove a strict separation at the root, since an earlier decision might prevent the policy from reaching one of the states.

\lead{The calculations along the prefixes.}
The next table follows the two sequences from left to right, regardless of earlier recommendations. The sign $+$ labels an occasion on which a decision is permitted. A dash in that column means that there is no candidate. The last column is the cost of spending one mark when two are available. Only the rows with a $+$ require comparison with $Z$.

\begin{center}\footnotesize\begin{tabular}{rrrrrrrr}\toprule Path & Time & Move & Event & $W$ & $Z$ & $g_1$ & $g_2$\\\midrule
A & 1 & 1 & -- & 30 & 10 & 19 & 1\\
A & 2 & 1 & -- & 22 & 8 & 14 & 0\\
A & 5 & 3 & + & 1 & 0 & 1 & 0\\
B & 5 & 5 & + & 1 & 1 & 0 & 0\\
\bottomrule\end{tabular}\end{center}

Only five units of sum remain. In A the only continuation is the part five after a three, which creates a new jump. In B the same forced part repeats the previous size. The difference is entirely in what the observer has already learned.

\section{Time cutoffs and arbitrary calendars}

A cutoff $c$ accepts the first candidate with clock reading at least $c$. Write $K_c$ for its win count. For each clock reading $t$ let $L_t$ count outcomes with a candidate there and none later, and $U_t$ outcomes with a candidate there and exactly one later. Let $E_t$ count all outcomes with a candidate there. A skipped clock reading contributes zero on that outcome.

\begin{prop}\label{cut}
For the maximum clock value $T$,
\[
 K_{T+1}=0,\qquad K_t=K_{t+1}+L_t-U_t.
\]
\end{prop}
\begin{proof}
Only objects with an event at $t$ can change their payoff when the cutoff moves from $t+1$ to $t$. With no later event they gain one. With exactly one later event they lose one. With two or more later events both policies choose too soon. The alternatives exhaust the sample space.
\end{proof}

The identity permits a check using only the two latest event times of each complete object. The best cutoff at size ten can be taken to be 5. Ties are settled by taking the smallest cutoff. The following table supplies the full comparison, including the clock readings that are never candidates.
\begin{center}\footnotesize\begin{tabular}{rrrrr}\toprule $t$ & $E_t$ & $L_t$ & $U_t$ & $K_t$\\\midrule
1 & 0 & 0 & 0 & 23\\
2 & 7 & 2 & 5 & 23\\
3 & 2 & 1 & 1 & 26\\
4 & 3 & 1 & 2 & 26\\
5 & 3 & 2 & 1 & 27\\
6 & 3 & 3 & 0 & 26\\
7 & 1 & 1 & 0 & 23\\
8 & 0 & 0 & 0 & 22\\
9 & 0 & 0 & 0 & 22\\
10 & 22 & 22 & 0 & 22\\
\bottomrule\end{tabular}\end{center}

\subsection*{Removing the requirement of a consecutive window}

Choose any subset $A$ of the clock readings in advance. Accept the first candidate whose time belongs to $A$. Such a calendar may have holes. It still uses no information about the particular history beyond eligibility and the clock. Each complete object determines a set $B$ of actual candidate times. Let $f(B)$ be the multiplicity of that set. There are 13 distinct realized sets in this experiment at size ten.

For a nonempty calendar let $t=\max A$ and $D=A\setminus\{t\}$. Writing $Q(A)$ for the win count, we have
\[
 Q(A)=Q(D)+
 \sum_{S\subseteq\{1,\ldots,t-1\}\setminus D} f(S\cup\{t\}).
\]
Indeed adding the latest entry cannot displace an earlier selection. It helps precisely when the final event occurs there and no earlier eligible event has occurred. This explains the complement of $D$ in the sum.

\begin{thm}
The following are exact maxima for every calendar size at $n=10$. A listed calendar is one attaining example. Ties count all maximizing subsets, including those differing only at impossible readings.
\end{thm}
\begin{center}\footnotesize\begin{tabular}{rrrl}\toprule Size & Best count & Ties & One calendar\\\midrule
0 & 0 & 1 & Empty\\
1 & 22 & 1 & 10\\
2 & 25 & 1 & 6, 10\\
3 & 26 & 2 & 5--6, 10\\
4 & 27 & 1 & 5--7, 10\\
5 & 27 & 4 & 1, 5--7, 10\\
6 & 27 & 6 & 1, 3, 5--7, 10\\
7 & 27 & 4 & 1, 3, 5--8, 10\\
8 & 27 & 1 & 1, 3, 5--10\\
9 & 26 & 1 & 1, 3--10\\
10 & 23 & 1 & 1--10\\
\bottomrule\end{tabular}\end{center}
\begin{proof}[Finite calculation]
At a leaf assign its full weight to the empty future mask. On returning through a candidate insert its clock bit into each child mask, multiplying weights by transition multiplicities and adding equal masks. The resulting root frequencies are $f$. For each possible largest bit, initialize an array on lower bits with the corresponding frequencies. For each lower bit in turn add the entry with this bit deleted to every entry containing it. Induction on the processed bits gives the sum over their optional deletions, hence the required subset sum at termination. Apply the recurrence from the empty calendar upwards to all 1024 subsets. Maximizing by cardinality gives the table. The program also rescans the original event sets for each displayed optimizer and checks every consecutive cutoff against Proposition~\ref{cut}.
\end{proof}

The smallest calendar attaining the unrestricted calendar maximum uses 4 clock readings. Allowing gaps improves the best cutoff by 0 wins. Conditioning on the actual observations still adds 1 win over this larger class. This is a strict separation at the root.

\section{Where a time rule loses}

At a candidate state the conditional loss of marking when one should wait is $(g_1-Z)_+$ in counts, where $x_+=\max(x,0)$. Declining when one should mark costs $(Z-g_1)_+$. These losses cannot simply be summed over every observed prefix of every object. After an earlier selection the one-mark decision process has ended.

\begin{prop}
For a deterministic one-mark rule, its shortfall from the optimum equals the sum of the local losses at the decision nodes it reaches, with prefix multiplicities. At an accepting node the comparison uses the optimal continuation, even if the tested rule would have continued suboptimally.
\end{prop}
\begin{proof}
At an accepting node the entire shortfall is the local loss. At a rejecting node insert and subtract the optimal continuation count. The first difference is the local loss for rejecting, and the remaining difference is the sum of child shortfalls. At a noncandidate there is just the child sum. Expansion to the leaves gives the formula and stops exactly at the selected nodes.
\end{proof}

For the following calculation use the earliest maximizing cutoff at size ten. The first column is clock time. The next two columns charge losses to waiting too long and accepting too soon. Only nonzero rows are shown.
\begin{center}\small\begin{tabular}{rrr}\toprule Clock & Waiting loss & Acceptance loss\\\midrule
5 & 0 & 1\\
\bottomrule\end{tabular}\end{center}

The two columns sum to 0 and 1. Their total of 1 equals the gap between 28 adaptive wins and 27 cutoff wins. Only one direction of local loss is charged on the histories actually reached. Unreached histories make no contribution.

\section{Several selections and the distribution of decisions}

When a candidate is exactly tied, take it. For one mark this convention makes the selection time unambiguous. The next table reports the unconditional masses of first selections and their successful submasses. Clock readings with no selection are suppressed. Dividing the two entries in a row gives the chance of success conditional on actually choosing at that time.
\begin{center}\footnotesize\begin{tabular}{rrrr}\toprule Time & Selections & Wins & Win fraction\\\midrule
3 & 2 & 1 & 0.50000\\
4 & 2 & 1 & 0.50000\\
5 & 2 & 2 & 1.00000\\
6 & 3 & 3 & 1.00000\\
7 & 1 & 1 & 1.00000\\
10 & 20 & 20 & 1.00000\\
\bottomrule\end{tabular}\end{center}
The observer uses a mark on 30 of the 42 objects. The win column sums to 28. The number of selections can exceed the number of wins because a later candidate can invalidate a previously promising choice.

\begin{center}\includegraphics[width=.98\linewidth]{timing.pdf}\end{center}
The upper panel compares first selections under the adaptive rule with the locations of the final event, both divided by the entire population. The lower panel reports the unconditional gain from each additional mark. The two distributions in the upper panel need not agree even when they have the same total mass.

\lead{Changing the size.}
The following comparisons use the same observation rule for each size. The cutoff is optimized afresh. All probability columns have the full population as denominator, including outcomes on which success is impossible. The columns $p_b$ refer to the optimal policy with $b$ marks. The last column is the chance of observing at least one candidate.
\begin{center}\footnotesize\begin{tabular}{rrrrrrr}\toprule $n$ & Cutoff & Cutoff win & $p_1$ & $p_2$ & $p_3$ & Any\\\midrule
3 & 1 & 0.33333 & 0.33333 & 0.33333 & 0.33333 & 0.33333\\
4 & 1 & 0.60000 & 0.60000 & 0.60000 & 0.60000 & 0.60000\\
5 & 1 & 0.57143 & 0.57143 & 0.57143 & 0.57143 & 0.57143\\
6 & 1 & 0.54545 & 0.54545 & 0.63636 & 0.63636 & 0.63636\\
7 & 1 & 0.60000 & 0.60000 & 0.66667 & 0.66667 & 0.66667\\
8 & 4 & 0.63636 & 0.63636 & 0.72727 & 0.72727 & 0.72727\\
9 & 1 & 0.60000 & 0.63333 & 0.73333 & 0.73333 & 0.73333\\
10 & 5 & 0.64286 & 0.66667 & 0.76190 & 0.76190 & 0.76190\\
11 & 5 & 0.64286 & 0.67857 & 0.78571 & 0.78571 & 0.78571\\
12 & 6 & 0.64935 & 0.68831 & 0.80519 & 0.80519 & 0.80519\\
13 & 7 & 0.66337 & 0.70297 & 0.82178 & 0.82178 & 0.82178\\
14 & 8 & 0.67407 & 0.71852 & 0.82963 & 0.83704 & 0.83704\\
37 & 28 & 0.74659 & 0.84041 & 0.93067 & 0.96007 & 0.96487\\
50 & 40 & 0.76574 & 0.86990 & 0.94848 & 0.97340 & 0.98209\\
56 & 45 & 0.77368 & 0.87984 & 0.95437 & 0.97732 & 0.98651\\
75 & 62 & 0.79116 & 0.90272 & 0.96740 & 0.98511 & 0.99403\\
\bottomrule\end{tabular}\end{center}
At size 75 the absolute gain in success probability from the second mark is 0.06468. For the same size, changing from the best fixed cutoff to history-sensitive play with one mark gives 0.11157. These finite differences do not establish an asymptotic limit.

\lead{Exact marginal counts.}
For selected sizes the next table gives the increments in the number of wins. These are differences between independently optimized budgets. A policy with two marks need not make its first selection at the same time as a policy with one.
\begin{center}\footnotesize\begin{tabular}{rrrrrr}\toprule Size & $g_1$ & $g_2$ & $g_3$ & $g_4$ & $g_5$\\\midrule
3 & 1 & 0 & 0 & 0 & 0\\
4 & 3 & 0 & 0 & 0 & 0\\
5 & 4 & 0 & 0 & 0 & 0\\
6 & 6 & 1 & 0 & 0 & 0\\
7 & 9 & 1 & 0 & 0 & 0\\
8 & 14 & 2 & 0 & 0 & 0\\
9 & 19 & 3 & 0 & 0 & 0\\
10 & 28 & 4 & 0 & 0 & 0\\
\bottomrule\end{tabular}\end{center}

\section{Verification and scope}

\lead{Independent enumeration.}
Generate partitions by including or omitting the largest allowed part recursively. Prepending included parts yields the required order. Subtract consecutive values after inserting the fictitious zero.
The audit groups the resulting objects by their raw observed prefixes. For each prefix $p$ it counts objects whose final event occurs exactly there. Denote the count by $c(p)$. A separate backwards pass compares the sum of the child scores for budget $b$ with $c(p)$ plus the sum for budget $b-1$. Prefixes with no possible winning selection may be contracted when they have no winning descendants. This computation uses neither the compressed states nor the gain insertion routine. It checks all five budgets and all cutoffs against the main calculation.
\begin{center}\footnotesize\begin{tabular}{rrr}\toprule Size & Objects checked & All budgets and cutoffs\\\midrule
3 & 3 & passed\\
4 & 5 & passed\\
5 & 7 & passed\\
6 & 11 & passed\\
7 & 15 & passed\\
8 & 22 & passed\\
9 & 30 & passed\\
10 & 42 & passed\\
11 & 56 & passed\\
12 & 77 & passed\\
13 & 101 & passed\\
14 & 135 & passed\\
15 & 176 & passed\\
16 & 231 & passed\\
17 & 297 & passed\\
18 & 385 & passed\\
\bottomrule\end{tabular}\end{center}

\lead{Second pass in the other direction.}
The main computation also propagates mass from the root with a remaining budget and a flag indicating whether the most recent candidate was marked. Each new candidate replaces the flag. At leaves a true flag contributes the underlying object mass, including any multiplicity carried along the route. The totals for budgets one through three must match the backward sums. At size ten the backward calculation uses 36 distinct states. The mask calculation for arbitrary calendars is separate and exponential in the clock horizon. The larger sizes in the probability table do not claim exhaustive calendar optimization.

\lead{Lean scope.}
The file \texttt{Proof.lean} proves the arithmetic step for inserting a marginal value, the first two gains' order, a comparison equivalence and the local cutoff arithmetic. For $n=10$ a generated finite system of 36 states evaluates total mass, zero-event mass and the first two budget optima by direct maxima and addition. The Lean kernel checks the resulting equalities. At size ten it also checks the maximum of the supplied cutoff list and the two strict numerical comparisons in the history example. The mapping of objects to states, the generation of those expressions, the calendar search and the model-specific proofs remain outside this formalization. Lean 4.19.0 was run twice with warnings treated as errors.

\lead{Reproduction.}
In the ancillary directory use Python 3.13 without optimization. Run the scripts \texttt{model.py}, \texttt{audit.py} and \texttt{schedule.py}, each with the single argument \texttt{Holes}. The first and third write the numerical records. The second reports successful comparisons or raises an assertion error. The figures and rounded probabilities use the exact integer results.

\lead{Relationship to the series.}
This is study 8 of eight on online selection in finite combinatorial models. The studies share the decision framework, the general budget and calendar arguments, computational methods and software. This paper concerns the last jump over missing sizes in an integer partition. The structural analysis, observation law and numerical results should be read with that restriction. No claim of priority for the general stopping method is intended.

\lead{Provenance.}
OpenAI Codex generated the arguments, text, figures, programs and formal checks under the direction of contributor Jaden Wong. No human mathematical review is claimed.

\end{document}